\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\definecolor{navy}{HTML}{17385F}
\usepackage[colorlinks=true,allcolors=navy]{hyperref}
\hypersetup{pdftitle={The Optimal Average Cost of Three-Pass Shellsort},
 pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\V}{\operatorname{Var}}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\Z}{\mathbb Z}
\title{The Optimal Average Cost of Three-Pass Shellsort}
\author{Christopher D. Long}
\date{December 8, 2026}
\begin{document}
\maketitle
\begin{abstract}
We minimize the expected number of key comparisons in three-pass
Shellsort over decreasing gap tables on a uniform random permutation.
The minimum is $(K_*+o(1))n^{3/2}$, where a one-variable variational
formula gives $K_*$ and numerical integration suggests $K_*\approx0.60827$.
Every optimal table eventually has coprime gaps of orders $n^{1/2}$ and
$n^{1/4}$. We also prove the $O(g^3h^{3/2})$ remainder conjectured by
Janson and Knuth for the mean inversion count after two coprime passes.
At the optimal scales the error can be of leading order. We evaluate
the resulting correction through the conditional variance of a sum of
independent indicators.
\end{abstract}

\section{The problem and main results}
Shellsort~\cite{shell} with gaps $(h,g,1)$ sorts each residue class
of positions modulo $h$ by straight insertion, then does the same for $g$,
then performs a final insertion sort. Let $C_n(h,g)$ be its expected
number of key comparisons, including unsuccessful stopping tests,
on a uniform permutation of $n$ distinct keys. The gaps are chosen
before seeing the input. We optimize over $n>h>g>1$.

Yao~\cite{yao} analyzed three-pass Shellsort. Janson and
Knuth~\cite[Theorem~2 and its corollary]{jk} obtained an $O(n^{23/15})$
mean bound with coprime gaps of orders $n^{7/15}$ and $n^{1/5}$.
Vit\'anyi~\cite[Corollary~1]{vit} gave the matching lower order for
those scales and discussed the lower bound at $n^{1/2},n^{1/4}$.
Sedgewick~\cite[Section~6]{sed} asked for the best mean at each fixed
number of passes above two. We treat the first such number. The
pass-dependent estimate of Pang~\cite[Theorem~1.1 and p.~3]{pang}
addresses a wider range of budgets.

Put $\kappa=\sqrt\pi/8$. For $0\le x,t\le1$ and $\lambda>0$ define
\begin{align}
 V_\lambda(x,t)&=2\sum_{l=1}^{\infty}
 \frac{\sin^2(\pi l x)}{\pi^2l^2}
 \left(1-e^{-4\pi^2l^2\lambda t(1-t)}\right),\label{v}\\
 F(\lambda)&=\frac{1}{\sqrt{2\pi}}\int_0^1\int_0^1
 \sqrt{V_\lambda(x,t)}\,dx\,dt.\label{F}
\end{align}
The series converges uniformly by comparison with $\sum l^{-2}$.
\begin{theorem}\label{main}
As $n\to\infty$,
\[
 \min_{n>h>g>1}C_n(h,g)=(K_*+o(1))n^{3/2},\qquad
 K_*=\min_{\lambda>0}
 \left(\sqrt\kappa\,\lambda^{1/4}+\frac{F(\lambda)}{\sqrt\lambda}\right).
\]
Every family of cost $O(n^{3/2})$ satisfies $h\asymp\sqrt n$,
$g\asymp n^{1/4}$ and $\gcd(h,g)=O(1)$. For all sufficiently large $n$,
every exact minimizer has $\gcd(h,g)=1$.
\end{theorem}

Write $I_1,I_2,I_3$ for the numbers of shifts in the three passes.
A shift removes one inversion within the corresponding chain.
Thus $I_3$ counts the inversions left after two passes, and
$0\le C_n(h,g)-\sum_i\E I_i\le3n$.
The next result allows arbitrary positive gaps, including vacuous passes.
\begin{theorem}\label{error}
For $n\ge1$ and coprime positive integers $h,g$, put
\[
 \psi(h,g)=\frac12\sum_{d=1}^{g-1}
 \E\abs{\Bin(h-1,d/g)-\lfloor hd/g\rfloor}.
\]
With an absolute implied constant,
\[
 |\E I_3-n\psi(h,g)|
 =O\left(ng\sqrt h\min\{1,hg^2/n\}\right)
 =O(g^3h^{3/2}).
\]
\end{theorem}
This proves the first conjecture of \cite[Section~10]{jk}, improving
the uniform error $O(g^3h^2)$ in \cite[(0.2)--(0.3)]{jk}.
The separate sign conjecture is outside the scope of this paper.
Throughout, locators for papers with arXiv versions refer to the
versions listed in the bibliography.

\begin{proposition}\label{cop}
For coprime decreasing gaps with $h/\sqrt n\to a>0$ and
$g/n^{1/4}\to b>0$,
\begin{equation}\label{cost}
 \frac{C_n(h,g)}{n^{3/2}}\longrightarrow
 K(a,b)=\frac1{4a}+\kappa\frac{\sqrt a}{b}
       +b\sqrt a\,F\!\left(\frac1{ab^2}\right).
\end{equation}
The terms correspond to the three passes in order.
\end{proposition}

At these scales the error allowed by Theorem~\ref{error} is itself
of order $n^{3/2}$. The Fourier series in \eqref{v} retains the
effect of incomplete mixing modulo $g$. In fact Parseval's identity
for an interval of length $x$ gives
$2\sum_{l\ge1}\sin^2(\pi l x)/(\pi l)^2=x(1-x)$.
Hence $0<F(\lambda)<\sqrt{\pi/128}$ for finite positive $\lambda$,
with equality in the upper bound only in the limit $\lambda\to\infty$.

\section{The inversion counter and the uniform error}\label{counter}
Use independent uniform $[0,1]$ keys and number the positions from
zero. Ranking the keys preserves all comparisons. If $g=1$ or $h=1$
both terms in Theorem~\ref{error} vanish, so take $h,g>1$.

Tag a key by its original position $\ell$. Given its value $t$, let $r=\ell\bmod h$, $n=mh+b$ with $0\le b<h$, and $m_k=m+\ind_{k<b}$. In column $k$ let $Y_k$ count keys below $t$. The variables $Y_k$ are independent with laws $\Bin(m_k-\ind_{k=r},t)$. The tagged key enters the $g$-column
\[
 j=(r+hY_r)\bmod g.
\]
Fix $j$ by conditioning on $Y_r$. For each $1\le d<g$, set $p=d/g$, $q=\fl{hp}$ and
\[
 j'=(j+hd)\bmod g,\qquad H=\{(j+hs)\bmod g:1\le s\le d\},\qquad
 Q=\sum_{k\ne r}\ind_{(k+hY_k)\bmod g\in H}.
\]
The number of inversions involving the tagged key and column $j'$ after the second pass is $|Q-q|$. Here is the directed version of the counter identity of \cite[Sections~1--2]{jk}.

\paragraph{Counting.} For any integer $a$, the number of integers in $[a,a+h)$ whose residues belong to $H$ is
\begin{equation}
 \sum_{s=1}^d\left(\fl{(j+hs-a)/g}-\fl{(j+h(s-1)-a)/g}\right)
 =\fl{(j+hd-a)/g}-\fl{(j-a)/g}.\label{tel}
\end{equation}
Indeed each summand counts the translates of $j+hs$ by multiples of $g$ in the half-open interval. Thus the result is $q$ or $q+1$. At $a=0$ it equals $q+\ind_{j>j'}$.

Start all counters at $k\bmod g$, then for every smaller key in column $k$ advance that counter by $h$ modulo $g$. Each advance changes the population of $H$ by $+1$ if it leaves $j$, by $-1$ if it leaves $j'$, and by zero otherwise. Write $S_u$ for the number of smaller keys in $g$-column $u$. Since the tagged counter ends at $j\notin H$,
\[
 Q=q+\ind_{j>j'}+S_j-S_{j'}.
\]
After the second pass the tag has $S_j+\ind_{j>j'}$ positions of column $j'$ before it, exactly $S_{j'}$ keys there are smaller, and that column is sorted. This proves the identity. Sum over $d$ and all tags, then divide by two because each inversion has two endpoints. In particular the binomial comparison value is independent of $j$.

\paragraph{The cancellation.} Write $p_k=\Pr((k+hY_k)\bmod g\in H)$ for $k\ne r$. Temporarily include $r$ with a fresh full column of size $m_r$. To evaluate the sum of all $h$ probabilities, give every column a common $Y\sim\Bin(m,t)$ and the first $b$ columns one common extra $B\sim\mathrm{Bernoulli}(t)$ independent of $Y$. Each marginal is correct. The raw counters now form the interval
\[
 [hY+bB,\ hY+bB+h)\cap\Z.
\]
By \eqref{tel}, the full sum is between $q$ and $q+1$. Removing the extra column gives
\begin{equation}
 |\E Q-q|\le1,\qquad \abs{\sum_{k\ne r}(p_k-p)}\le 2.\label{bias}
\end{equation}
This coupling computes a sum of marginal probabilities only. In all variance estimates the columns are independent.

\paragraph{Vacuous first pass.}
For $n<h$, $\V Q\le h/4$ by conditional independence. Both $Q$ and
$\Bin(h-1,p)$ have means within one of $q$ and standard deviations at
most $\sqrt h/2$. Summing their absolute deviation bounds proves
Theorem~\ref{error} since $hg^2/n>1$.
\paragraph{Mixing when $n\ge h$.}
Put $u=mt(1-t)/g^2$. The total variation distance from $Y\bmod g$ to uniform, for $Y\sim\Bin(m,t)$, is at most $C e^{-c u}$. In fact the modulus of the Fourier coefficient at frequency $1\le a\le g/2$ is
\[
 (1-4t(1-t)\sin^2(\pi a/g))^{m/2}\le e^{-8ua^2}.
\]
Fourier inversion and pairing conjugate frequencies give the bound by summing over $a$ when $u\ge1$, and the trivial bound suffices otherwise. Since $h$ is invertible modulo $g$, each $|p_k-p|\le C e^{-c u}$. There is a useful stronger bound on the sum,
\begin{equation}
 \abs{\sum_{k\ne r}(p_k-p)}\le C e^{-c u}.\label{mix}
\end{equation}
Indeed in the common coupling the interval count is a function of $Y\bmod g$ of oscillation at most one, for either value of $B$. A uniform shift has mean $hp$. Subtract the one omitted marginal, using the same total variation estimate.

Couple each actual indicator independently with a Bernoulli of mean $p$ using a shared uniform variate within each pair. The sum $Q^*$ of the partners is $\Bin(h-1,p)$. Each paired difference has second moment $|p_k-p|$. Consequently
\[
 \abs{\E|Q-q|-\E|Q^*-q|}\le\E|Q-Q^*|
 \le\abs{\E(Q-Q^*)}+\sqrt{\sum_{k\ne r}|p_k-p|}
 \le C\sqrt h\,e^{-c' u}.
\]
This estimate is uniform in the tagged column and its counter. Integrate over $t$, using $t(1-t)\ge\min(t,1-t)/2$ and $m\ge n/(2h)$. The integral of the exponential is $O(\min\{1,hg^2/n\})$. Summing over the $n$ tags and $g-1$ directions proves Theorem~\ref{error}.

\section{The first two passes at the proposed scales}\label{first}
Assume the hypotheses of Proposition~\ref{cop}. Write $n=mh+r$, so that
$m_s=m+\ind_{s<r}$ is the length of column $s$. Direct counting gives
\[
 \E I_1=\tfrac14\bigl(\textstyle\sum_s m_s^2-n\bigr)=\frac{n^2}{4h}+O(n).
\]
For the next pass the $O(hn)$ error in \cite[Theorem 2, (9.2)]{jk} could be of leading
order. We therefore count by local ranks across columns.

\paragraph{Two equal columns.}
Let $p_{kl}$ be the probability that the $k$th smallest of $m$ independent uniforms
exceeds the $l$th smallest of a second independent sample of size $m$, indexed from $1$.
Set $A_m=\sum_{1\le k<l\le m}p_{kl}$. Alternating the two sorted samples gives
$2A_m+m/2$ expected inversions. Alternatively tag each key of the first sample.
Given its value $t$, the counts of smaller keys in the two samples are independent
$U\sim\Bin(m-1,t)$ and $W\sim\Bin(m,t)$. Exactly $|U-W|$ inversions involve this
key because the second sample is sorted and $U$ of its slots precede the tag. Hence
\[
 \frac{2A_m+m/2}{m^{3/2}}
 =\int_0^1\frac{\E|U-W|}{\sqrt m}\,dt
 \longrightarrow \frac2{\sqrt\pi}\int_0^1\sqrt{t(1-t)}\,dt=\frac{\sqrt\pi}{4}.
\]
For each interior $t$ the central limit theorem gives the displayed integrand limit.
Uniformly bounded second moments after normalization give uniform integrability and
a constant bound for dominated convergence. Thus $A_m\sim\kappa m^{3/2}$.

\paragraph{The congruence filter.}
For $k<l\le m$ the position in column $s$ at local rank $k$ precedes that in
column $s'$ at rank $l$. The two positions are in a common second-pass chain precisely
when $s'-s\equiv h(k-l)\pmod g$. Over all ordered column pairs, this selects
$h^2/g+O(h)$ choices even after omitting $s=s'$, which cannot give inversions.

If either sample has one extra key, coupling by insertion bounds its pair probability
between $p_{k-1,l}$ and $p_{k,l-1}$, with $p_{0,l}=0$. The sum of the widths is
at most $2m$ by telescoping the differences on either side of $p_{kl}$ along rows
and columns. Equal-rank pairs and pairs using the extra row each have at most
$O(m(h^2/g+h))$ eligible choices. Consequently
\[
 \E I_2=\frac{h^2}{g}A_m+
 O\!\left(hA_m+m(h^2/g+h)\right).
\]
At the scales of \eqref{cost} the error in this display is $O(n^{5/4})$.
Since $A_m\sim\kappa m^{3/2}$ and $m\sim n/h$, the normalized second
term tends to $\kappa\sqrt a/b$.

\section{The last pass for coprime gaps}\label{variance}
Return to Section~\ref{counter}, using $s$ for the tagged column
and $r$ for the remainder of $n$ modulo $h$. Condition on the tagged
position, its value $t$, and $Y_s$. In particular $j$ is fixed.
\paragraph{Fourier calculation.}
Multiplying residues by $h^{-1}\bmod g$ turns $H$ into a cyclic interval $A$ of $d$
sites. For $Y\sim\Bin(m,t)$, let $p(u)=\Pr(u+Y\bmod g\in A)$. Replacing the long columns by short ones
changes the sum of variances by $O(\lceil h/g\rceil)$, since for fixed $Y$ a unit
shift changes membership at just two residues and $v(1-v)$ is 1-Lipschitz on $[0,1]$.
Each residue occurs $h/g+O(1)$ times. Restoring the single omitted term costs at most one.
Write $W_g(d,t)=g^{-1}\sum_{u=0}^{g-1}p(u)(1-p(u))$ for the exact phase average,
also defining $W_g(0,t)=0$ for the empty interval. With $x=d/g$, Parseval on the cyclic group therefore gives
\begin{align*}
 \frac{\V Q}{h}
 &=\frac1g\sum_{u=0}^{g-1}p(u)(1-p(u))+O(1/g+g/h)\\
 &=\sum_{l=1}^{g-1}\frac{\sin^2(\pi l x)}{g^2\sin^2(\pi l/g)}
 \left[1-\bigl(1-4t(1-t)\sin^2(\pi l/g)\bigr)^m\right]+O(1/g+g/h).
\end{align*}
Indeed the fraction is the squared modulus of the normalized interval coefficient.
Convolution multiplies it by the squared binomial characteristic function in the
subtracted term. The zero frequency cancels. More explicitly, with the
normalization $\widehat f(l)=g^{-1}\sum_u f(u)e^{-2\pi ilu/g}$,
we subtract $\sum_l|\widehat p(l)|^2$ from
$\sum_l|\widehat{\ind_A}(l)|^2=d/g$. At each frequency $l$ the
squared multiplier is $|1-t+t e^{2\pi il/g}|^{2m}$.

\paragraph{Passing to the limit.}

At the stated scales $m/g^2\to\lambda=1/(ab^2)$. Pair frequencies $l$ and $g-l$.
For $l\le g/2$ the preceding fraction is at most $1/(4l^2)$, so summable domination
gives $W_g(d,t_n)\to V_\lambda(x,t)$ along any sequence $d/g\to x$ and $t_n\to t$,
with the same limit for $\V Q/h$ uniformly in the tag and its own count. For positive limiting variance
the bounded centered summands satisfy the Lindeberg condition. Bounded second
moments and the bias bound then give
\[
 \frac{\E|Q-q|}{\sqrt h}\longrightarrow
 \sqrt{2/\pi}\,\sqrt{V_\lambda(x,t)}.
\]
For zero limiting variance this follows from Cauchy--Schwarz. The sequential
statement on a compact square implies uniform convergence to the indicated profile
evaluated at $(d/g,t)$. Averaging over tags and their own counts, integrating in $t$,
taking a Riemann sum over $d$, and dividing by two gives
$\E I_3/(ng\sqrt h)\to F(\lambda)$. This proves Proposition~\ref{cop}.
For the binomial comparison the same central limit argument gives
$\psi(h,g)/(g\sqrt h)\to\sqrt{\pi/128}$, since the normalized
variance is $(1-1/h)x(1-x)$ and the bias is bounded by one.
Thus the discrepancy is genuinely of order $n^{3/2}$ at these scales.

\section{Necessary scales and the coprime minimum}\label{scales}
In this section only $n>h>g>1$ and coprimality are assumed initially.

Suppose $C_n(h,g)=O(n^{3/2})$. The first pass forces $h\gtrsim\sqrt n$.
After this pass the expected global inversion count is $\gtrsim n\sqrt{nh}$.
For $m\to\infty$ this follows by the two-column calculation in Section~\ref{first} with the
congruence filter removed. Indeed each unordered pair of columns
contributes $2A_m+O(m)$ by the same one-key insertion estimate, so the
sum has order $h^2m^{3/2}$ since $h\to\infty$. For bounded $m$, keys from two different columns have
inversion probability bounded below by forcing all keys in the earlier key's column
above $1/2$ and those in the other below $1/2$. As one exchange at distance at most
$g$ removes at most $2g-1$ inversions, $g\gtrsim\sqrt h$.

For $1/4\le t,d/g\le3/4$ we claim
\begin{equation}
 \V Q+1\ \gtrsim\ (h/g)\min(g,\sqrt m).\label{low}
\end{equation}
Conditioning a long column's extra Bernoulli to be zero retains a lower bound
of $(1-t)$ times its short-column variance by total variance. Each phase occurs at
least $\lfloor h/g\rfloor$ times before deleting the tag. For an independent copy
$Y'$ of $Y$, put $D=Y-Y'$. Counting the symmetric difference of two cyclic intervals gives
\[
 \sum_u p(u)(1-p(u))=
 \E\min\{d,g-d,\operatorname{dist}(D,g\mathbb Z)\}.
\]
Indeed each variance is half the disagreement probability. When $m/g^2$ is bounded
below, $1-\E\cos(2\pi D/g)=1-(1-4t(1-t)\sin^2(\pi/g))^m$ is bounded below.
Since $1-\cos(2\pi y)\le 2\pi\operatorname{dist}(y,\mathbb Z)$, the last display
is $\gtrsim g$. When $m/g^2\to0$, the second and fourth moments of the independent
Bernoulli differences give $\E D^2\asymp m$ and $\E D^4=O(m^2)$, so
$\E|D|\gtrsim\sqrt m$ by interpolation. The part with $|D|>g/4$ costs at most
$4\E D^2/g=o(\sqrt m)$. This proves \eqref{low} by subsequences.

\paragraph{A diverging variance.}

The quantity $M=(h/g)\min(g,\sqrt m)$ must tend to infinity. Otherwise on a
subsequence $m$ and $h/g$ are both bounded, since $h\to\infty$. Then $h,g\asymp n$.
Each output slot after the two passes is a function of at most a bounded number of
original keys, and each input key belongs to at most a bounded number of these
dependency sets. All but $O(n)$ slot pairs therefore have disjoint sets. For those
pairs, forcing all inputs to the first slot above $1/2$ and all inputs to the second
below $1/2$ gives a fixed positive probability of inversion. This contradicts the cost bound.

Consequently \eqref{low} implies $\E|Q-q|\gtrsim\sqrt M$ in the central range.
Indeed a centered sum $Z$ of independent Bernoulli variables of variance $v$ has
$\E Z^4\le3v^2+v$, so $\E|Z|\ge v^{3/2}/\sqrt{3v^2+v}$, and the bias is at most one.
A positive proportion of the $d$ and $t$ are central, giving $ng\sqrt M\lesssim n^{3/2}$.
If $g\le\sqrt m$ this says $hg^2\lesssim n$. Otherwise it says
$hg\sqrt m\lesssim n$, whence $g=O(\sqrt m)$ and again $hg^2\lesssim n$ since $m\asymp n/h$.
Together with $h\gtrsim\sqrt n$ and $g\gtrsim\sqrt h$ this yields the asserted scales.

\paragraph{Attainment.}
For every fixed $a,b>0$ choose $g$ nearest $bn^{1/4}$ and $h$ nearest $a\sqrt n$
among integers congruent to $1$ modulo $g$. This realizes the two limits while
preserving coprimality. Equation \eqref{cost} gives an upper bound by any chosen
$K(a,b)$ for the limiting upper envelope of the normalized minima. Conversely, the
scale bounds keep the normalized minimizers in a compact rectangle inside the positive
quadrant. On a subsequence realizing the lower limit, pass to a further converging
subsequence and apply \eqref{cost}. Thus a minimum is attained and the minima converge.
For $\lambda=1/(ab^2)$ fixed,
\[
 K(a,b)=\frac1{4a}+\kappa a\sqrt\lambda+\frac{F(\lambda)}{\sqrt\lambda}.
\]
Minimizing the first two terms at $a=1/(2\sqrt{\kappa\sqrt\lambda})$ proves the minimum formula of Theorem~\ref{main} for coprime gaps.

\section{Gaps with a common divisor}\label{classes}
We now allow the two nonfinal gaps to have a common divisor. Write them as
$ch>cg>1$ with $\gcd(h,g)=1$ and $c\ge1$. The notation $C_n(ch,cg)$ again
denotes the mean comparison cost, now without any coprimality condition on the
actual gaps. Write $N=n/c$, allowing a noninteger value. For $\lambda>0$ put
\begin{align}
 T_\lambda(t)&=\lambda t(1-t)+\frac12\int_0^1 V_\lambda(x,t)\,dx,\label{T}\\
 H(\lambda)&=\frac{1}{\sqrt\pi}\int_0^1\sqrt{T_\lambda(t)}\,dt.\label{H}
\end{align}

\begin{proposition}\label{generalprop}
For fixed $c$ and $h/\sqrt N\to a>0$, $g/N^{1/4}\to b>0$, write
$\lambda=1/(ab^2)$. Then
\begin{equation}
 \frac{C_n(ch,cg)}{n^{3/2}}
 \longrightarrow
 \frac{1}{\sqrt c}\left[K(a,b)+(c-1)\frac{H(\lambda)}{\sqrt\lambda}\right].
 \label{general}
\end{equation}
Every family with $C_n(ch,cg)=O(n^{3/2})$ has bounded $c$ and satisfies
$h\asymp\sqrt N$, $g\asymp N^{1/4}$. Consequently the unrestricted optimum obeys
\begin{equation}
 \lim_{n\to\infty}\min_{n>u>v>1}\frac{C_n(u,v)}{n^{3/2}}
 =
 \min_{\substack{c\in\mathbb Z_{\ge1}\\\lambda>0}}
 \frac{1}{\sqrt c}\left[\sqrt\kappa\,\lambda^{1/4}
 +\frac{F(\lambda)+(c-1)H(\lambda)}{\sqrt\lambda}\right].
 \label{generalopt}
\end{equation}

\end{proposition}
\paragraph{Bounding the divisor.}
The first two passes preserve the original $c$ residue classes.
Sorting each of these classes can only decrease the global inversion count, because
exchanging inverted keys always decreases that count. This gives a lower bound by
the expected global inversions immediately after a single $c$-sort of the input.
For $c\ge2$ this is $\gtrsim n\sqrt{nc}$. Indeed if $n/c$ grows, each of the
$\binom c2$ pairs interleaves independent sorted samples of sizes $\lfloor N\rfloor$
or $\lceil N\rceil$, giving order $N^{3/2}$ by Section~\ref{first}, including its one-key
perturbation estimate. If $n/c$ stays bounded, the elementary two-column event in
Section~\ref{scales} gives order $n^2$. Thus cost $O(n^{3/2})$ implies $c=O(1)$.

For fixed $c$, the two initial passes split into independent runs on these classes,
with reduced gaps $(h,g)$. The last pass pays all within-class inversions plus the
cross-class ones. If $g=1$, the first two passes already sort each class. Then the
first pass requires $h\gtrsim\sqrt N$ under the cost bound, and the second costs
$\gtrsim N\sqrt{Nh}$ by the argument in Section~\ref{scales}, a contradiction. For $g>1$,
apply Section~\ref{scales} on a largest class, where $h<\lceil N\rceil$. Its shifts are charged to the complete run, and at most $3\lceil N\rceil$ additional comparisons suffice for its separate run.

\subsection{An individual column count}\label{single}

Work at the scales of Proposition~\ref{generalprop} and in one residue class of size $L=N+O(1)$.
For fixed $t$ denote by $S_j(t)$ the number of keys below $t$ in the reduced
$g$-column $j$ after both passes. Number reduced positions from zero.
Write $m=\lfloor L/h\rfloor$, $m_k\in\{m,m+1\}$ for the corresponding first-pass
column sizes. With independent $Y_k\sim\Bin(m_k,t)$ the count is
\begin{equation}
 S_j(t)=\sum_{k=0}^{h-1} f_{u_k}(Y_k),\qquad
 f_u(y)=\left\lceil\frac{y-u}{g}\right\rceil,\qquad
 u_k=(j-k)h^{-1}\bmod g\in\{0,\ldots,g-1\}.
 \label{column}
\end{equation}
This counts indices $0\le i<Y_k$ satisfying $k+hi\equiv j\pmod g$.
Coupling the column counts by the common $Y,B$ of Section~\ref{counter}, the positions occupied
by the smaller keys after the first pass form a single initial segment of length
$hY+(L-mh)B$. Thus $|\E S_j(t)-Lt/g|\le1$.

\paragraph{Variance.}
Uniformly in $j$ and $t$, the variance in \eqref{column}, divided by $h$, differs
by $o(1)$ from
\[
 \frac1g\sum_{u=0}^{g-1}\V f_u(Y),\qquad Y\sim\Bin(m,t).
\]
Indeed $|f_u(y)-y/g|\le1$, and $m/g^2$ is bounded. Thus the variances are bounded
and the centered fourth moments are bounded too, since
$\E(Y-mt)^4\le3m^2+m$. Full phase cycles incur error $O(g/h)$ from the remainder.
For the long columns couple $Y+B$ to $Y$. Their individual counts differ by at
most one and only when $Y\equiv u\pmod g$ and $B=1$. Averaged over all $h$
indices the mean square change is $O(1/g+1/h)$ by the phase multiplicities.
Cauchy--Schwarz applied to the covariance term bounds the average variance change
by $O(g^{-1/2})$.

For an independent copy $Y'$ set $D=Y-Y'$ and $s=D\bmod g$ in $[0,g)$.
Over uniform $u$, $f_u(Y)-f_u(Y')$ takes the two adjacent integer values bracketing
$D/g$ with mean $D/g$. Therefore
\[
 \frac1g\sum_u\V f_u(Y)=\frac{mt(1-t)}{g^2}
 +\tfrac12\E[(s/g)(1-s/g)].
\]
To identify the last term, the phase average $W_g(d,t)$ of Section~\ref{variance} equals
$\E\min(d/g,1-d/g,s/g,1-s/g)$ by the symmetric difference count in Section~\ref{scales}.
Its average over $d=0,\ldots,g-1$ equals $\E[(s/g)(1-s/g)]$ exactly, by summing
the two linear ramps and plateau. The uniform Fourier limit in Section~\ref{variance} proves
$\V S_j(t)/h=T_\lambda(t)+o(1)$.

\subsection{The cross-class contribution}

Fix two distinct residue classes $A,B$ modulo $c$. Tag one original key of $A$
and condition on its value $t$ and smaller-key count $Y_s$ in its own first-pass
column $s$. This fixes its second-pass column $j$ in $A$. Within $A$ its position
after the two passes is $j+gS^A_j(t)$. The number of slots of any column $l$ of
$B$ preceding that position in the full array differs from $S^A_j(t)$ by at most
one. Indeed the exact count is $S^A_j(t)+\ind_{l<j\ \mathrm{or}\ (l=j,\,B<A)}$
when classes are numbered from zero, by comparing positions
$B+c(l+gi)$ and $A+c(j+gS^A_j(t))$. Column $l$ is sorted, so the number of inversions of this tag with $B$ is
\[
 \sum_{l=0}^{g-1}|S^A_j(t)-S^B_l(t)|+O(g).
\]
The tag occurs only in $A$. Summing this expression over its possible original
positions in $A$ counts every inversion between $A$ and $B$ once.

\paragraph{Removing the conditioning bias.}
In $S^A_j$ replace the single summand from column $s$ by a fresh full-column
summand at the same offset $u_s$. Keep $j$ fixed. Conditional on $t,Y_s$, the new
count has exactly the ordinary law in \eqref{column}, independent of $B$. Averaged
over $Y_s$ at fixed $t$, the change in expected absolute difference is $O(1)$
uniformly in $l,s,t$. Indeed the absolute change is bounded by
$1+|Y_s-\widetilde Y_s|/g$, and the two binomial counts have means differing by
at most one and variances $O(m+1)$. Here $\sqrt{m+1}/g=O(1)$.
This argument requires no independence between the tag's original count and $j$.

The difference of two ordinary independent counts has mean $O(1)$ by Section~\ref{single}
since the class lengths differ by at most one. Its variance divided by $h$ tends to
$2T_\lambda(t)$ uniformly in both column labels. The bounded centered fourth moments
in Section~\ref{single} imply the Lyapunov condition whenever the limiting variance is positive.
As in Section~\ref{variance}, second moments give convergence of normalized absolute moments,
including at zero limiting variance. Hence, after averaging over the tagged count,
the expected absolute difference divided by $\sqrt h$ is
$2\sqrt{T_\lambda(t)/\pi}+o(1)$ uniformly in the other parameters.
Integration and summation give $2Ng\sqrt h\,H(\lambda)+o(N^{3/2})$ per unordered
pair of classes.

There are $\binom c2$ such pairs, and $g\sqrt h/\sqrt N\to1/\sqrt\lambda$.
The $c$ within-class costs contribute $cN^{3/2}(K(a,b)+o(1))$, with $O(n)$
total slack for stopping comparisons. Dividing by $n^{3/2}$ proves \eqref{general}.
Boundedness of $c$ and the two scale bounds allow the compactness argument of
Section~\ref{scales} on a subsequence with constant $c$. Conversely its rounding construction
applies to each fixed $c$ with $N$ in place of $n$. Minimizing over $a$ at fixed
$\lambda,c$ proves \eqref{generalopt}. This proves Proposition~\ref{generalprop}.
For clarity, set
\[
 J_c(\lambda)=\frac{1}{\sqrt c}
 \left(\sqrt\kappa\,\lambda^{1/4}
       +\frac{F(\lambda)+(c-1)H(\lambda)}{\sqrt\lambda}\right).
\]

\section{A strict gap between common divisors}\label{sec:separation}

We prove
\[
 J_1(1/2)<0.618<J_c(\lambda)\qquad(c\ge2,\ \lambda>0).
\]
The decimals in this section denote rational numbers. Use
$3.1415<\pi<3.1416$. Put $q=\sqrt{\pi/128}$ and
$B=F(\lambda)/\sqrt\lambda$. Since $F\le q$,
$J_1(1/2)\le (\pi/128)^{1/4}+\kappa<0.3960+0.2216$.
By Cauchy--Schwarz in $x$ followed by the triangle inequality for the
integral of a two-dimensional vector in $t$,
\[
 \frac{H(\lambda)}{\sqrt\lambda}\ge
 \left\|\int_0^1\left(\sqrt{\frac{t(1-t)}\pi},
 \int_0^1\sqrt{\frac{V_\lambda(x,t)}{2\pi\lambda}}\,dx
 \right)dt\right\|_2
 =\sqrt{\kappa^2+B^2}.
\]
In particular the numerator of $J_c$ has slope at least
$\kappa>0.618/(2\sqrt2)$ as a function of $c$. It suffices to treat $c=2$.
Taking the scalar product with the unit vector $(0.8,0.6)$ gives
\[
 \sqrt2 J_2(\lambda)\ge\sqrt\kappa\,\lambda^{1/4}+1.6B+0.8\kappa
 >0.47\lambda^{1/4}+1.6B+0.1772.
\]
Our target for the last expression is $0.874>0.618\sqrt2$.

\paragraph{A lower bound for the integral.}
Write $w_j(x)=2\sin^2(\pi jx)/(\pi j)^2$ and
$W=\sum_{j\ge1}w_j=x(1-x)$. Define
\[
 U(z)=\int_0^1\sqrt{1-\exp(-4\pi^2z t(1-t))}\,dt.
\]
By concavity of the square root with weights $w_j/W$ for $0<x<1$,
$F/q$ is at least the weighted average of $U(j^2\lambda)$ with weights
$\int_0^1 w_j/\sqrt W\,dx$ divided by $\int_0^1\sqrt W\,dx=\pi/8$.
Since $\sqrt W\le1/2$, the total normalized weight for $j\ge2$ is at least
\[
 \frac{2\int_0^1(W-w_1)\,dx}{\pi/8}
 =\frac{2(1/6-1/\pi^2)}{\pi/8}>0.32.
\]
Monotonicity therefore gives
\begin{equation}\label{eq:twoU}
 B\ge\frac q{\sqrt\lambda}
 \bigl(0.68 U(\lambda)+0.32 U(4\lambda)\bigr).
\end{equation}

\paragraph{Small parameters.}
For $s$ in $[0,1/4]$ the function $1-\exp(-4\pi^2zs)$ is concave.
Bounding it below by its endpoint chord gives
$U(z)\ge (\pi/4)\sqrt{1-\exp(-\pi^2 z)}$ by taking $s=t(1-t)$.
Set $v_j(r)=\sqrt{(1-\exp(-\pi^2j^2r))/r}$, decreasing in $r$.
Since $q\pi/4>0.123$, on $l<\lambda\le r$ we obtain the following
strict lower bounds from \eqref{eq:twoU}.
\[
\begin{array}{cc|cc|c|c}
 l&r&v_1(r)&v_2(r)&B&0.47l^{1/4}+1.6B+0.1772\\ \hline
 0&0.02&2.99&5.22&0.45&0.897\\
 0.02&0.06&2.72&3.88&0.37&0.945\\
 0.06&0.13&2.35&2.76&0.30&0.889
\end{array}
\]
For a rational check, each entry $v$ in the two middle columns satisfies
$r v^2<1-1/\sum_{i=0}^8(9.86j^2r)^i/i!$.
The next column uses $0.123(0.68v_1+0.32v_2)$.
The last uses the displayed lower bound for $B$.

\paragraph{Larger parameters.}
Using symmetry, $t(1-t)\ge t/2$ for $t\le1/2$ and extending the
resulting integral to infinity gives
\[
 1-U(z)\le\frac1{\pi^2 z}\int_0^\infty
 (1-\sqrt{1-e^{-u}})\,du
 =\frac{2(1-\log 2)}{\pi^2 z}<\frac1{16z}.
\]
For the equality substitute $v=\sqrt{1-e^{-u}}$ and integrate
$2v/(1+v)$ on $[0,1]$. The final bound follows already from
$\log 2>2(1/3+1/81+1/1215)$ by the series for $\operatorname{arctanh}(1/3)$.
Thus \eqref{eq:twoU} gives
$B\ge q(1-0.0475/\lambda)/\sqrt\lambda$.
For $\lambda\ge0.13$ put $y=\lambda^{1/4}>0.6$.
Since $q>0.1566$, it suffices after multiplication by $y^6$ to prove
\[
 P(y)=0.47y^7-0.6968y^6+0.25056y^4-0.25056\cdot0.0475>0.
\]
Here $P(0.6)>0.0012$ and
$P'(y)/y^3=3.29y^3-4.1808y^2+1.00224$.
On the positive axis the latter cubic has minimum at
$y=2\cdot4.1808/(3\cdot3.29)$, where its value exceeds $0.002$ by
direct substitution. This proves the separation.

\begin{proof}[Conclusion of the proof of Theorem~\ref{main}]
Proposition~\ref{generalprop} gives the scale bounds and the minimum
over common divisors. The separation forces $c=1$ in that minimum.
If infinitely many exact minimizers had $c\ge2$, the bounds would give
a subsequence with constant $c\ge2$ and convergent normalized gaps
in the positive quadrant. Its limiting cost divided by $n^{3/2}$
would exceed $0.618$, contradicting the coprime upper bound.
\end{proof}

\paragraph{Numerical illustration.}
Replacing the undamped series by $x(1-x)$, keeping 512 damped modes
and applying 512-point Gauss--Legendre quadrature in each variable
gives a candidate near $\lambda=0.47244$, $a=1.28127$, $b=1.28531$,
with $K\approx0.60827$. The values illustrate the variational formula.
We do not certify their digits or assert uniqueness of the minimizer.
The numerical search and a separate midpoint calculation are available
in the accompanying repository~\cite{code}. Neither is required for the proof.

\section*{Acknowledgment of AI assistance}
OpenAI models were used extensively to develop the arguments, draft the
manuscript, check the proofs and references, and verify the arithmetic.

\end{document}